\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,pdftitle={Uniqueness of Markoff numbers},pdfauthor={Nhat Minh Doan}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Uniqueness of Markoff numbers}
\author{Nhat Minh Doan}
\date{15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that every sufficiently large Markoff number occurs as the maximum of a unique sorted Markoff triple, using the recent explicit height theorems of Alp\"oge and collaborators. We give an explicit bound for the possible exceptions. The argument combines the geometry of the Markoff tree, estimates for traces of matrix products, and height inequalities for rational points.
\end{abstract}

\section{Introduction}
A Markoff triple is a solution in positive integers of
$$a^2+b^2+m^2=3abm.$$
We arrange its entries so that $a\le b\le m$. The largest entry $m$ is a Markoff number. The first examples are $(1,1,1)$, $(1,1,2)$, $(1,2,5)$ and $(1,5,13)$. Frobenius asked whether $m$ determines the other two entries \cite{Frobenius}. This is the Markoff uniqueness conjecture; Aigner's book gives a detailed account of its history and its connections with quadratic forms, continued fractions and combinatorics \cite{Aigner}.

On the modular once-punctured torus, a Markoff number corresponds to a simple closed geodesic of length $\ell$ through
$$3m=2\cosh(\ell/2).$$
The conjecture says that geodesics of equal length are related by a symmetry of the torus \cite{Schmutz,LangTan}. McShane and Rivin express simple length as a norm on homology \cite{McShaneRivin}. This makes equal lengths a question about integer points on a convex curve.

Earlier uniqueness results impose arithmetic conditions on $m$ or on $3m\pm2$. Baragar treated prime cases \cite{Baragar}; Schmutz and Button established prime-power cases \cite{Schmutz,ButtonPrime}. Lang and Tan gave an elementary independent proof for prime powers \cite[Theorem 1.1]{LangTan}. Button subsequently treated products of a prime power with a small factor \cite{ButtonIdeals}. Zhang obtained further criteria when $3m-2$ or $3m+2$ is a prime power, four times a prime power, or eight times a prime power \cite{Zhang}. Srinivasan gave elementary proofs and criteria in terms of quadratic forms of discriminant $9m^2-4$ \cite{Srinivasan}. These results explain the role of quadratic fields in the problem.

There are also general estimates and results for most Markoff numbers. Zagier studied the growth of the Markoff tree \cite{Zagier}. Doan, Li and Nguyen \cite[Corollary 1.5]{DLN} proved that the number of sorted triples with maximum $m$ is
$$O((\log\log(3m))^2).$$
Chen proved that the proportion of repeated maxima among Markoff numbers up to $X$ tends to zero as $X$ tends to infinity \cite{Chen}. Finite verification gives a different kind of information: Tan and Zhang report uniqueness for $m\le10^{500000}$ \cite{TanZhang}, and Heffern reports a lattice certificate for the first $2.627\times10^{33}$ Markoff numbers in numerical order \cite{Heffern}. A bound by numerical rank and a bound by magnitude should be distinguished.

We prove that only finitely many Markoff numbers can fail uniqueness and give an explicit bound for them. To state the bound, define repeated exponentiation by
$$T_0(x)=x,  T_{j+1}(x)=2^{T_j(x)}$$
for nonnegative integers $j$, and put
$$a_0=10^{16}14^5,  E=T_5(a_0),  F=T_5(10^{16}(E+6)^5).$$

\begin{theorem}\label{thm:main}
Every Markoff number $m\ge M_*$ is unique, with
$$M_*=2^{34000\cdot2^{24576}F^4}<T_{11}(a_0+1).$$
\end{theorem}

The bound is far beyond the finite ranges cited above. The theorem therefore leaves a finite part of the uniqueness conjecture unresolved.

The arithmetic inputs are the explicit truncated Vojta inequality and an $abc$ inequality uniform in the degree of the number field, from the recent work of Alp\"oge and collaborators \cite{AlpogeV,AlpogeABC}. Sutherland's reports record independent checks of the corresponding formal statements \cite{SutherlandV,SutherlandABC}. Section~\ref{sec:quant} states the precise inequalities and explains their specialization to our varieties. These external checks concern the cited arithmetic statements; the Markoff argument is given here.

OpenAI's December 11 manuscripts provide a separate approach to the same arithmetic questions. Theorem A of \cite{OpenAIVojta} computes an exceptional set and an additive constant in the truncated Vojta inequality for points of bounded degree. Theorem A of \cite{OpenAIABC} gives an explicit rational $abc$ bound, while its Theorems B and C treat moving divisors and curves over number fields of bounded degree. We cite these results for their relation to the method. The numerical value of $M_*$ uses the specific constants in Section~\ref{sec:quant}, including their dependence on the field degree.

Here is the idea of the proof. Suppose $(a,b,m)$ and $(u,v,m)$ are distinct sorted triples. Replacing the maximum by the other root gives
$$d=3ab-m,  e=3uv-m.$$
These entries are different: $m$ and $d$ determine $ab$ and $a^2+b^2$, and hence the unordered pair $\{a,b\}$. Interchange the triples so that $d<e$. We call $d$ and $e$ their parents.

The Markoff equation gives
$$a^2+b^2=md,  3ab=m+d,$$
and therefore
$$ (3d+2)m+2d=3(a+b)^2,  (3d-2)m-2d=3(b-a)^2.$$
There are analogous identities for $e$. Their square factors make prime divisors occur with even multiplicity. A truncated count records each prime once, so these identities create a gap between the height and the truncated count. This is the form of arithmetic information used in Vojta's conjecture \cite[Conjecture 2.3]{Vojta}.

First, a height comparison for the two rational numbers $2b/a-3m$ and $2v/u-3m$ forces $d<m^\eta$ for every fixed $\eta>0$ once $m$ is large enough. A second comparison gives a polynomial relation in $1/m,1/d,1/e$. After $d$ is fixed, a nonzero relation restricts the paths in the Markoff tree. The trace formula along such a path then provides a square equation with a root of odd multiplicity. Applying the $abc$ inequality at this root bounds $\log m$ in terms of $\log d$, contradicting the first estimate for large $m$.

If the relation becomes identically zero after $d$ is fixed, then its coefficients bound the possible integers $d$. A final height comparison on a surface treats these bounded parents. The degree and coefficient bounds suffice throughout; a classification of the exceptional curves and surfaces is unnecessary. The last section carries out the numerical comparisons.

\section{Height conventions}\label{sec:vo}
All logarithms are natural unless the base is specified. We use the absolute logarithmic Weil height $h$; see \cite[Chapters 1 and 2]{BombieriGubler}. For a rational number $p/q$ in lowest terms, for instance, $h(p/q)=\log\max(|p|,|q|)$. Set
$$\delta_K=\frac{\log|\operatorname{Disc}(K)|}{[K:\mathbb Q]}.$$
For $z\in K\setminus\{0,1\}$, let $r_K(z)$ be the sum of $\log N\mathfrak p/[K:\mathbb Q]$ over finite primes $\mathfrak p$ at which $z$ or $1-z$ is not a unit.

On a smooth projective variety $Y$ with a reduced normal crossings divisor $D$, write $K_Y$ for a canonical divisor and $N^{(1)}_{D,S}$ for the truncated counting function associated with the specified local heights. At a place of good reduction outside $S$, it counts $\log p$ when a rational point reduces to the boundary, and zero otherwise. Section~\ref{sec:quant} gives the precise local-height construction used here.

\section{The elementary geometry of the Markoff tree}\label{sec:tree}

Throughout the proof, set $L=\log(3m)$ for a pair of distinct sorted triples with common maximum $m$. The coefficient sum of a polynomial means the sum of the absolute values of its coefficients. Viewing the Markoff equation as a quadratic in one entry, we may replace that entry by the other root and keep the other two fixed. This is a Vieta move. For a sorted triple $(a,b,m)$ with $m>2$, we call the new entry $d=3ab-m$ its parent. The roots $m,d$ are positive because $md=a^2+b^2$. The value at $b$ is $a^2+(2-3a)b^2<0$ unless $a=b=1$. Thus $d<b$ and descent ends at $(1,1,2)$ or $(1,1,1)$ \cite{Markoff}. The move preserves pairwise coprimality. Descent to the initial triples therefore proves that the three entries are pairwise coprime. None is divisible by $3$, since the equation modulo $3$ would then force all three to be divisible by $3$. Thus $\gcd(d,m)=\gcd(3ab,m)=1$. If $4$ divided $m$, then the other entries would both be odd, contrary to the equation modulo $4$.

The size estimates we need follow directly from the equation. Since $a\le b\le m$, we have $m/3\le ab\le m$. In particular,
$$
 \frac{m}{9a^2}\le d=\frac{a^2+b^2}{m}\le\frac{2m}{a^2}.
$$
For each triple set $s=2b/a-3m$. For $m\ge5$, the slope has absolute value between $m$ and $3m$. The reduced denominator of $s$ is $a/\gcd(2,a)$, so its logarithmic height differs from $\log m+\log a$ by a bounded absolute constant. The key identity is
$$
 (2b-3ma)^2+4a^2=m^2(9a^2-4).
$$
At every odd prime power $p^j$ exactly dividing $m$, it gives $s^2+4\equiv0\pmod{p^{2j}}$. Over the real numbers, $s$ lies within $2m/a^2$ of $-3m$.

For $m\ge5$, the two smaller entries are distinct, $b\ge2a$, and $m>2b$. Indeed, apart from $(1,1,1)$ and $(1,1,2)$, descent passes through $(1,2,5)$. At a triple with $b\ge2a$, evaluation of the quadratic at $2b$ gives $(5-6a)b^2+a^2<0$, so $m>2b$. The two increasing moves retain either $(a,m)$ or $(b,m)$, and therefore preserve the ratio bound. This proves both inequalities by induction. Odd prime divisors of an entry are $1$ modulo $4$, since the other two squares sum to zero modulo such a prime.
The parents $d,e$ of distinct triples with common maximum are different: $m,d$ determine both $ab=(m+d)/3$ and $a^2+b^2=md$, hence determine the unordered pair.

\section{Descent in the Markoff tree}
A polynomial relation between a maximum and its parent entry gives an approximate rational relation between their logarithms. We show how this restricts the part of the Markoff tree in which the triple can lie.

Take a descending path from $(a,b,m)$, stopping just after replacing a maximum by an entry $c$. Let $x\ge y$ be the two entries not changed in this final move. Reversing the path starts with the triple $(c,x,y)$ and first replaces $c$ by $3xy-c$. It then makes a sequence of increasing moves ending at $(a,b,m)$. To record this sequence, assign $(1,0)$ to $x$, $(0,1)$ to $y$, and the sum of the two retained vectors to each new maximum. The last maximum has vector $(q-p,p)$. The two retained vectors at each step have determinant of absolute value one, so $0<p<q$ and $\gcd(p,q)=1$. We also allow the empty path, with $c=a$, $x=m$, $y=b$, $q=1$, and $p=0$. We will see that $q$ is the length of a matrix word representing $m$, not the number of moves.

\begin{lemma}\label{lem:descent}
If $0\le p_0\le q_0/2$, $\gcd(p_0,q_0)=1$ and
$$
|q_0\log(3a)-p_0L|\le B,
$$
then either $L\le q_0(B+2q_0\log 2)$ or there is a path with $q=q_0$ and $\log(3c)\le B+2q_0\log 2$.
\end{lemma}
\begin{proof}
For $p_0=0$ use the empty path. Otherwise assign the two smaller entries the weights $r=p_0$, $s=q_0-p_0$. For a descending triple with maximum $z$ and retained entries $x,y$,
$$
\log(3x)+\log(3y)=\log(3z)+\theta,  0<\theta\le\log 2,
$$
because the other root is at most $z$. Initially $|s \log(3a)-r \log(3b)|\le B+p_0\log2$, and $L\le \log(3a)+\log(3b)$.

When $r<s$ and the entry $x$ of weight $r$ is smaller, replace the maximum $z$ by $w$ and use the pair $x,w$ with weights $r,s-r$. The new maximum is $y$. Since $\log(3x)+\log(3w)=\log(3y)+\theta'$, the absolute error increases by at most $r\log2$. The weight sum drops by $r$. If $s<r$, interchange the roles first.

To see when these subtractions are legitimate, express the upper bound for $L$ as $A \log(3x)+B' \log(3y)$, starting at $A=B'=1$. On replacing $y$ by the pair $x,w$, the coefficients become $A+B',B'$. The invariant is $Ar+B's=q_0$. If $r<s$ but $x\ge y$, the error is at least $\log(3x)$, so $L\le q_0(B+2q_0\log 2)$. This also covers ties in entry size. The argument with the roles exchanged covers $s<r$.

Finally $r=s=1$ by coprimality. If both entries are one, the bound on $L$ follows immediately from $A+B'=q_0$. Otherwise the next descent creates $c$ with
$$
\log(3c)\le |\log(3x)-\log(3y)|+\log 2.
$$
Before the last step, the weight sum has decreased from $q_0$ to two, so all subsequent errors, including the last descent, cost at most $(q_0-1)\log2$. Together with the initial error, this is less than $2q_0\log2$. The coefficients $A,B'$ count the two letters in the reconstruction from this pair, since a newly created maximum adds its two letter counts. Hence $q=A+B'=q_0$.
\end{proof}

For either $R=d$ or $R=2b/a$, we have
$$
0\le\log R\le L,  |\log R+2\log(3a)-L|\le\log5.
$$
Indeed $d(3a)^2/(3m)=(1+d/m)^2(1+a^2/b^2)/3$ and $(2b/a)(3a)^2/(3m)=2(1+d/m)$. For the second choice the last error is at most $\log3$.

Suppose $|j\log R-kL|\le B$ for integers $1\le j\le J$ and $k$. Since $0\le\log R\le L$, replacing $k$ by the nearest integer in $[0,j]$ cannot increase the error. Applying Lemma~\ref{lem:descent} with the reduced fraction $(j-k)/(2j)$ gives either $L\le2JW$ or a path satisfying
$$q\le2J, \text{ and } \log(3c)\le W,$$
where
$$W=B+J(\log5+4\log2)<B+5J.$$

Suppose a nonzero integral polynomial $P(m,d)$ of degree at most $D$ and coefficient sum at most $H$ vanishes. Choose a monomial $m^i d^j$ of largest value among the monomials with nonzero coefficient. Cancellation requires a different monomial of value at least $m^i d^j/H$: the absolute value of the leading contribution is at least $m^i d^j$, whereas the sum of the absolute coefficients is at most $H$. If the powers of $d$ coincide, this implies $m\le H$. Otherwise, comparing their logarithms gives
$$|j'\log d-k'L|\le\log H+D\log3$$
with $1\le j'\le D$. The preceding argument applies with $J=D$ and $W=\log H+6D$, since $\log3+\log5+4\log2<6$. In the first case $m\le H$ already gives $L\le2DW$.

\section{Trace polynomials along paths}
Fix a path with data $(c,q)$ as above. Put
$$
\Delta=\sqrt{9c^2-4},  \lambda=(3c+\Delta)/2,
  t=(\lambda x-y)/c.
$$
The parameter $t$ has norm $-1$ in $\mathbb Q(\sqrt{9c^2-4})$. In the chosen real embedding $t>1$, since $x\ge y$ and
$$
x=c(t+t^{-1})/\Delta, 
y=c(\lambda^{-1}t+\lambda t^{-1})/\Delta.
$$
In particular $t\ge\sqrt{\lambda}$. Set $w=3c/\Delta$ and consider the matrices
$$
B=\begin{pmatrix}wt&t\\(w^2-1)t^{-1}&wt^{-1}\end{pmatrix},
  E=\operatorname{diag}(\lambda^{-1},\lambda).
$$
Both determinants are one. The traces of $B,EB,E$ are $3x,3y,3c$. Starting with $B,EB$, multiply the current two words to obtain each new maximum, then retain the product and one of its two parents. The identity
$$
\operatorname{tr}(UV)+\operatorname{tr}(UV^{-1})=\operatorname{tr}(U)\operatorname{tr}(V)
$$
proves the recursion. At the initial pair, $\operatorname{tr}(B(EB)^{-1})=3c$. If a pair of words $U,V$ is replaced by $U,UV$, the trace of their quotient is $\operatorname{tr}(V)$; if it is replaced by $UV,V$, the trace of their quotient is $\operatorname{tr}(U)$. This proves by induction that the traces, divided by three, follow exactly the Markoff recursion. 

Thus $m$ is a Laurent polynomial with positive coefficients and powers $q,q-2,\ldots,-q$. Every exponent occurs. Indeed, a term of the trace of a product of $q$ matrices is determined by a cyclic sequence of $q$ row indices, each equal to one or two. Every matrix entry is a positive multiple of $t$ or $t^{-1}$ according to its row. Choosing exactly $j$ indices equal to two produces a positive term of exponent $q-2j$. Its leading term is
$$
T=\frac13 w^q t^q\lambda^{-p}.
$$
At $t=1$, the maximum absolute row sum of either matrix, in either embedding of $\mathbb Q(\lambda)$, is at most $9c$. This follows from $w\le3/\sqrt5$, $w^2-1\le4/5$ and $\lambda<3c$. The absolute row-sum norm is submultiplicative, and the trace is at most twice that norm. Dividing by three shows that the coefficient sum of $M(t)=m$ is at most $(9c)^q$ in either embedding. The leading coefficient is at least $1/(3(3c)^q)$. Moreover, multiplication by $(9c^2-4)^q$ clears all algebraic denominators. Indeed, the starting Laurent polynomials for $x,y$ have integral coefficients after multiplying by $9c^2-4$. At each increasing move the two retained word lengths add to the new word length, and the discarded word has smaller length. The recursion therefore preserves this denominator bound. Consequently, with $\ell=\log(3c)$,
$$
|L-q\log t|\le3q\ell,
0<\frac{m-T}{T}\le 3(27c^2)^q (9c)^2 m^{-2/q}.
$$
The second estimate uses $m\le(9c)^qt^q$ and the gap of two between consecutive exponents. Also $m\ge2^{q-1}$. At each increasing move the discarded entry is at most the product of the retained entries, so the new maximum is at least twice their product. Initially the two word lengths are one and their entries are positive. Induction on the increasing moves proves the estimate for every word of length $q$.

\begin{lemma}\label{lem:distinct}
If two paths to the same maximum have equal leading terms, then their final sorted triples coincide.
\end{lemma}
\begin{proof}
Take the absolute norm of $3T$ in the compositum of the two real quadratic fields, raised to the power two divided by the field degree. This gives
$$
\left(\frac{9c^2}{9c^2-4}\right)^q.
$$
Its $3$-adic valuation is $2q$ because $3\nmid c$. Thus the two values of $q$ agree. The function $9c^2/(9c^2-4)$ is strictly decreasing for $c\ge1$, so the values of $c$ agree. For $q=1$, equality recovers $t$ and both starting entries. For $q>1$ we have
$$
\beta=t_1/t_2=\lambda^{(p_1-p_2)/q},
  c^2\beta\in\mathbb Z[\lambda].
$$
The latter inclusion follows from the norm $-1$ of $t_2$. Suppose the reduced exponent is $h/n$ with $n>1$. By B\'ezout, $\epsilon=\lambda^{1/n}$ belongs to the field, since $\epsilon^h=\beta$ and $\epsilon^n=\lambda$. The element $\epsilon$ is a product of integer powers of $\beta$ and $\lambda$, by B\'ezout's identity. Both have norm one, so $\epsilon$ has norm one. Since $\epsilon^n=\lambda$, integrality is transitive and $\epsilon$ is an algebraic integer. Its real value is greater than one, and its conjugate is its reciprocal. Thus its trace $j$ is an integer at least three. Define $U_0=0$, $U_1=1$, $U_{i+1}=jU_i-U_{i-1}$. We have $\epsilon^i=U_i\epsilon-U_{i-1}$ and $\gcd(U_n,U_{|h|})=1$: consecutive terms are coprime and $U_{i+k}=U_iU_{k+1}-U_{i-1}U_k$ gives Euclidean reduction. Conjugate if $h<0$. As $\mathbb Z[\epsilon^n]=\mathbb Z+\mathbb Z\epsilon^n$, comparing coefficients of $\epsilon$ in $c^2\epsilon^{|h|}\in\mathbb Z[\epsilon^n]$ gives $U_n\mid c^2U_{|h|}$. The coprimality just proved gives $U_n\mid c^2$. Since
$$
U_n^2(j^2-4)=9c^2-4,
$$
we get $U_n\mid 4$. This excludes $n\ge3$ since $U_3=j^2-1\ge8$. For $n=2$ we would have $j^2=3c+2$, impossible modulo three.

It follows that $p_1=p_2$ and $t_1=t_2$. The starting ordered entries coincide. The counts $(q-p,p)$ recover the path uniquely: in the current ordered basis of the two word vectors, subtract the smaller target coefficient from the larger to decide which parent to retain. Equal coefficients signal the last multiplication. This recovers the final triple up to order.
\end{proof}

\section{Comparing the leading terms}
Choose paths for the two triples independently and use subscripts to distinguish their data. Define
$$
Q=\max(q_1,q_2),  S=q_1\ell_1+q_2\ell_2.
$$
\begin{theorem}\label{thm:logs}
For two distinct triples with common maximum and every choice of their paths,
$$L<6.6\cdot10^{13}Q\ell_1\ell_2 S(1+\log(2L)).$$
\end{theorem}
\begin{proof}
Write $t=z\lambda^n$ with $1\le z<\lambda$ and $n\ge0$. Then
$$
3T=\eta^q\lambda^{b_0},  \eta=3cz/\Delta,  b_0=qn-p.
$$
We have $|b_0|\le2L$, by $q\le\log(2m)/\log2$, $\eta>1$, $T<m$, and $\lambda\ge(3+\sqrt5)/2$. The absolute heights satisfy
$$
h(\lambda)\le\ell/2,  h(\eta)\le3\ell/2.
$$
Indeed $cz$ belongs to $\mathbb Z[\lambda]$ and $z'=-1/z$. The conjugate of $\eta$ is $3c/(z\Delta)$. An integral quadratic polynomial for $\eta$ has leading coefficient $\Delta^2$, since $c\Delta(z+1/z)$ is an integer. The product of the maxima of one and the two conjugate absolute values is bounded by $(3c)^2/\Delta$, using $z<3c$ and $\Delta>1$. This proves the height estimate even if the polynomial is reducible, by the quadratic height formula with conjugates counted with multiplicity.

Order the paths so that $T_1>T_2$, possible by Lemma~\ref{lem:distinct}. Apply Matveev's theorem \cite{Matveev}, in the real form stated in \cite[Theorem 2]{dd}, to $\Lambda=T_1/T_2-1$, with bases
$$
\lambda_1,  \lambda_2,  \eta_1^{q_1}/\eta_2^{q_2}.
$$
The field degree is at most four. Take exponent bound $2L$ and height parameters $2\ell_1,2\ell_2,6S$. These also dominate the absolute real logarithms. Omit trivial factors when necessary. Since
$$
1.4\cdot30^6\cdot3^{4.5}\cdot16(1+\log 4)\cdot24<1.313\cdot10^{14},
$$
we obtain
$$
\log|\Lambda|>-1.313\cdot10^{14}\ell_1\ell_2 S(1+\log(2L)).
$$
Because $T_1<T_2+(m-T_2)$, we have $0<\Lambda<(m-T_2)/T_2$. The tail estimate gives $\log|\Lambda|\le10S-2\log(m)/Q$. Hence
$$
L<\frac{1.313\cdot10^{14}}2 Q\ell_1\ell_2 S(1+\log(2L))+5QS+\log3.
$$
Since $\ell_i\ge\log3$, the last two terms fit within the difference between $6.6\cdot10^{13}$ and $1.313\cdot10^{14}/2$ times $Q\ell_1\ell_2 S(1+\log(2L))$. This gives the claimed bound.
\end{proof}

\begin{theorem}
Suppose nonzero integral polynomials $F(m,d)$ and $G(m,e)$ vanish for two distinct triples with common maximum, each of degree at most $D\ge1$ and coefficient sum at most $H$. Put $W=\log H+6D$. Then
$$\frac{L}{1+\log(2L)}<5.28\cdot10^{14}D^2W^3.$$
\end{theorem}
\begin{proof}
Apply the two descent estimates. Unless $L\le2DW$, the two paths satisfy $Q\le2D$, $\ell_i\le W$, and $S\le4DW$. Thus $Q\ell_1\ell_2 S\le8D^2W^3$, as required.
\end{proof}

\section{Separating the two rational slopes}
We next pass from two separate parent equations to one equation in the two slopes. The difficulty is that even large parents might a priori give very close slopes. We control this by descending both pairs until the choices of the smaller entry disagree.

\begin{lemma}\label{lem:cross}
Let $(x,y)$ and $(u,v)$ be the smaller entries of two sorted Markoff triples with maxima at least five. If $x<u$ and $y>v$, then
$$
\log(2y)\log(u/x)+\log(2x)\log(y/v)\ge3(\log2)^2.
$$
\end{lemma}
\begin{proof}
If $u\ge2x$, use $y>v\ge2u\ge4$. If $y\ge2v$ and $x\ge4$, the second term suffices. For $x<4$ we have $x=1$ or $2$, and the next larger possible Markoff entry is at least $2x$.

In the remaining case $x\ge2$. Let $w$ be the smaller root of $T^2-3xyT+x^2+y^2$, and let $w'$ be the corresponding root for $u,v$. For real $y\ge2x$ and $x\ge1$, evaluation at $y/(2x)$ gives $w\le y/(2x)$. The larger root $z$ is at least $(5/2)xy$. Put $R=(y^2-x^2)/(y^2+x^2)$. Differentiation gives
$$
\frac{\partial\log w}{\partial\log x}=-\frac{zR+w}{z-w},
\frac{\partial\log w}{\partial\log y}=\frac{zR-w}{z-w}.
$$
The derivative with respect to $\log y$ is positive and at most one, since $R\ge3/5$ and $w/z\le1/(5x^2)$. The derivative with respect to $\log x$ has absolute value at most $1+1/(2x^2)$. Integrating along the segment in logarithmic coordinates yields $w>w'$ and
$$
\log(w/w')\le (1+1/(2x^2))\log(u/x)+\log(y/v).
$$
The triple $(x,w,y)$ has largest entry $y$, and $x,w\ge2$ since $w>w'\ge1$. Thus $y\ge(5/2)xw$ by descent. Using $\log(2x)/(2x^2)\le(\log4)/8<\log(5/4)$ gives
$$
\log(2w)+(1+1/(2x^2))\log(2x)\le \log(2y).
$$
It follows that the original expression is at least
$$
\log(2w)\log(u/x)+\log(2x)\log(w/w').
$$
If $x,w$ and $u,w'$ have the same ordering, this is the expression for the next two sorted pairs. Each new maximum is smaller. The entries of each new pair are distinct since $x,u\ge2$. If their orderings differ, we must have $w\ge2x$ and $u\ge2w'$. The two log differences then sum to at least $2\log2$, and each weight is at least $\log4$. This finishes the descent.
\end{proof}

Put $R_1=2b/a$, $R_2=2v/u$, and $s_i=R_i-3m$. For this calculation only, order the triples so that $R_2>R_1$. The function giving the smaller root with inputs $a,m$ decreases strictly with $a$ on $m\ge2a$, by the same derivative. Thus $u<a$ and $v>b$. Lemma~\ref{lem:cross} yields
$$
\log(R_2/R_1)\ge \frac{3(\log2)^2}{\log(2m)}.
$$
In particular,
$$
\frac{R_2}{2L}\le s_2-s_1\le R_2,
  m\le |s_1|\le3m.
$$
For the lower bound use $1-\exp(-1/L)\ge1/(2L)$. For the upper estimates recall $b<m/2$.

\section{Polynomial relations between the slopes}
\begin{theorem}\label{thm:slope}
Let $F\in\mathbb Z[S_1,S_2]$ be a nonzero polynomial of degree at most $D\ge1$ and coefficient sum at most $H$. If $F(s_1,s_2)=0$ for two distinct triples with common maximum, put $W=\log H+D\log(2000L)$. Then
$$\frac{L}{1+\log(2L)}<3\cdot10^{19}D^{10}W^3.$$
\end{theorem}
\begin{proof}
Exchange the variables when necessary to arrange $R_2>R_1$. Expand $F(S,S+Z)$, whose coefficient sum in absolute value is at most $2^D H$. Comparison of the two largest unweighted monomial absolute values at $(s_1,s_2-s_1)$, as above, gives
$$
|j\log R_2-kL|\le\log H+D\log(12L)
$$
for integers $|j|,|k|\le D$ not both zero. Here we used $|\log|s_1|-L|\le\log3$ and the separation estimate of the preceding section. If $j=0$, the conclusion follows at once. Otherwise take $j>0$ after changing signs. The descent lemma gives either $L\le2DW$ or a path for the second triple with $q\le2D$ and $\ell=\log(3c)\le W$, since $12\exp(5)<2000$.

Fix this path. Use $t$ as a variable and denote the Laurent polynomials giving the second triple by $U(t),V(t),M(t)$. Their values at our parameter are $u,v,m$. Each has exponents between $-q$ and $q$. For the empty path use $U=c$, $V=y$, $M=x$. In either real embedding, the coefficient sum of each polynomial is at most $(9c)^q$, and multiplication by $(9c^2-4)^q$ gives algebraic integer coefficients. These statements follow directly from the two matrices and division of their traces by three: for integrality one can also start with $x,y,c$, whose coefficients become integral after multiplication by $9c^2-4$, and apply the integer recursion $3xy-c$ at each step.

Consider the Laurent polynomial
$$
P(t,Z)=U(t)^D F\big(Z-3M(t),2V(t)/U(t)-3M(t)\big).
$$
It is nonzero. Indeed, $2V/U-3M$ is nonconstant. For a nonempty path $U,V$ have positive word lengths adding to $q$, so $V/U$ grows more slowly than $M$ as $t$ tends to infinity. For the empty path $2y/c-3x$ has nonzero leading coefficient $(2\lambda^{-1}-3c)/\Delta$. Thus the leading coefficient of $F$ in its first variable cannot vanish identically after substitution. We have $P(t,R_1)=0$ at the given parameter.

The powers of $t$ range from $-2qD$ to $2qD$ and those of $Z$ from $0$ to $D$. Put $B=H5^D(9c)^{2qD}$ and $A=(9c^2-4)^{2qD}$. In both embeddings the coefficient sum in absolute value is at most $B$ by expansion, and $AP$ has integral coefficients in the quadratic field. Hence each nonzero coefficient of $P$ has absolute value at least $1/(A^2B)$ by its norm. Comparing the two largest absolute monomial values at the positive parameter gives
$$
|j\log R_1-k\log t|\le 2\log(AB),
  |j|\le D,  |k|\le4qD
$$
with $(j,k)\ne(0,0)$. Now use $|L-q\log t|\le3q\ell$. Since $2\log(AB)\le2\log H+2D\log5+16qD\ell$, we obtain
$$
|qj\log R_1-kL|\le 34 q^2DW.
$$
If $j=0$, this bounds $L$ directly. Otherwise a second application of the descent lemma gives $q_1\le2qD$ and $\ell_1\le40q^2DW$, unless $L\le80q^3 D^2W$. The two paths now satisfy
$$
Q\ell_1\ell_2(q_1\ell_1+q_2\ell_2)
\le 6480 q^6D^4W^3\le414720D^{10}W^3.
$$
Theorem~\ref{thm:logs} proves the stated estimate. The direct bounds for $L$ in the other cases are smaller.
\end{proof}

\section{Why a square equation has a root of odd multiplicity}

We turn from pairs of curves to a single equation in three variables. From here on we again order the triples by their opposite entries, $d<e$. Reconstruct the second triple by a path of data $(c,q)$ as in the leading-term calculation. Its maximum is $m=M(t)$, with $M(T)$ the associated Laurent polynomial over $K_0=\mathbb Q(\lambda)$. Both $t$ and $t^{-1}$ are integral outside primes dividing $c$, by their norm and the definition of $t$. The first Markoff triple has the exact square identities
$$
(a+b)^2=((3d+2)m+2d)/3,
$$
$$
(b-a)^2=((3d-2)m-2d)/3.
$$
Indeed $a^2+b^2=md$ and $3ab=m+d$. If $m=M(t)$ is reconstructed from the second triple as above, set
$$
A_0=(9c^2-4)^q,
$$
$$
P_\pm(T)=A_0T^q((3d\pm2)M(T)\pm2d).
$$
These are polynomials of degree exactly $2q$ over $K_0$, with integral coefficients and nonzero constant terms. At the parameter giving the two triples they satisfy
$$
P_+(t)=3A_0t^q(a+b)^2,  P_-(t)=3A_0t^q(b-a)^2.
$$

\begin{lemma}\label{lem:odd}
For two distinct triples with common maximum at least one of $P_+,P_-$ has a root of odd multiplicity over an algebraic closure.
\end{lemma}
\begin{proof}
Suppose all roots of both polynomials have even multiplicity. The leading coefficients are positive. After the substitution $T=Z^2$, the Laurent polynomials
$$
((3d\pm2)M(Z^2)\pm2d)/3
$$
are squares of real Laurent polynomials. This follows by factoring $P_\pm$ into a positive leading coefficient times the square of a real monic polynomial, and dividing by $3A_0 Z^{2q}$. Choose the signs of the square roots at $Z=\sqrt t$ so that they equal $a+b$ and $b-a$ there. Their half-sum and half-difference give real Laurent polynomials $b(Z),a(Z)$ having the original values at $\sqrt t$ and satisfying
$$
a(Z)^2+b(Z)^2=dM(Z^2),  3a(Z)b(Z)=M(Z^2)+d.
$$
Consequently $(d,a(Z),b(Z))$ lies on the parent conic.

Let $\lambda_d=(3d+\sqrt{9d^2-4})/2$. The two Laurent polynomials
$$
\lambda_d b(Z)-a(Z),  a(Z)-\lambda_d^{-1}b(Z)
$$
have product $d^2$. They are units in the Laurent polynomial ring $\mathbb R[Z,Z^{-1}]$. Its units are precisely nonzero constants times powers of $Z$, as follows by comparing the highest and lowest exponents in a product. Thus the forms are $\alpha Z^h,\beta Z^{-h}$ with $\alpha\beta=d^2$ and $h\ne0$, since $M$ is nonconstant. At the positive parameter value they have positive product and positive sum. Hence $\alpha,\beta>0$. Solving the two linear equations gives $b(Z)=(\alpha Z^h+\beta Z^{-h})/\sqrt{9d^2-4}$ and $a(Z)=(\lambda_d^{-1}\alpha Z^h+\lambda_d\beta Z^{-h})/\sqrt{9d^2-4}$. The polynomial $M(Z^2)=3a(Z)b(Z)-d$ has exactly three nonzero terms, of exponents $2h,0,-2h$. Its constant coefficient is $4d/(9d^2-4)>0$, and the product of its two extreme coefficients is
$$
\frac{9d^4}{(9d^2-4)^2}.
$$

On the other hand $M(Z^2)$ has precisely $q+1$ nonzero terms by the path expansion. Hence $q=2$, which is a single increasing move from $(c,x,y)$. In this case $M=3xy-c$ has extreme coefficient product $9c^4/(9c^2-4)^2$ by the same conic calculation. Equality of the two products implies $c=d$, since $s^2/(9s^2-4)$ strictly decreases on the positive integers. A single increasing move produces the second triple whose opposite entry is precisely $c$. This gives $e=c=d$, contrary to distinctness. Thus an odd root exists.
\end{proof}

\section{A bound for the discriminant}
\begin{lemma}\label{lem:disc}
Let $K=\mathbb Q(\theta)$ be a number field of degree $N$. Then
$$
\delta_K\le(N-1)(2h(\theta)+\log2).
$$
No integrality assumption on $\theta$ is required.
\end{lemma}
\begin{proof}
Let $f(X)=a_0X^N+a_1X^{N-1}+\cdots+a_N$ be the primitive integral minimal polynomial of $\theta$, with $a_0>0$. For $1\le i<N$ put $w_i=a_0\theta^i+a_1\theta^{i-1}+\cdots+a_{i-1}\theta$. At a finite place where $|\theta|\le1$ this element is integral. At a finite place where $|\theta|>1$, the equation $f(\theta)=0$ gives $w_i=-a_i-a_{i+1}\theta^{-1}-\cdots-a_N\theta^{-(N-i)}$, again integral. Thus $1,w_1,\ldots,w_{N-1}$ span a full-rank sublattice of the ring of integers. Its discriminant equals $\operatorname{Disc}(f)$ by the triangular change of basis from $1,\theta,\ldots,\theta^{N-1}$ with determinant $a_0^{N-1}$. Consequently the field discriminant divides $\operatorname{Disc}(f)$. If $\theta_1,\ldots,\theta_N$ are the conjugates, then
$$
|\operatorname{Disc}(f)|\le 2^{N(N-1)}\left(a_0\prod_i\max(1,|\theta_i|)\right)^{2(N-1)}.
$$
Taking the logarithm and dividing by $N$ proves the claim by the usual Mahler-measure formula for the height of an algebraic number.
\end{proof}

\section{The height of the path parameter}\label{sec:pathheight}
The root of odd multiplicity allows us to apply the $abc$ inequality. Outside a controlled set of primes, a prime dividing the difference between the path parameter and this root must divide it to even order. This saves a factor of two in the radical, while the height of the root and the discriminant of its field are bounded by the coefficients of the trace polynomial.
\begin{lemma}\label{lem:pathdata}
Suppose the second triple is reconstructed with path data $(c,q)$. Set
$$U=\log(3d)+\log(3c), \text{ and }B=3(q+1)U.$$
There are a number field $K$ of degree at most $4q$, an element $z\in K\setminus\{0,1\}$ and a finite set $S$ of finite primes of $K$ such that, writing $s_K(S)$ for their normalized logarithmic sum,
$$
s_K(S)\le14qB, \text{ and }\delta_K\le12qB, \text{ and }h(t)\le h(z)+B,
$$
and
$$r_K(z)\le s_K(S)+\tfrac12(h(z)+\log2), \text{ and }L\le2qh(t)+3q\log(3c).$$
\end{lemma}
\begin{proof}
Let $P$ be one of the two polynomials with an odd-multiplicity root $\alpha$, as in Lemma~\ref{lem:odd}. Put $K=\mathbb Q(\lambda,\alpha)$ and $n=4q$.
The degree of $K$ is at most $n$. The logarithm of the upper bound
$$
(9c^2-4)^q((3d+2)(9c)^q+2d)
$$
for the coefficient sum in either embedding, plus $\log(2q+1)$, is at most $B$. Indeed, write $\ell=\log(3c)$ and $\ell_d=\log(3d)$. The logarithm is at most $3q\ell+q\log3+\ell_d+\log(7/3)$; use $2q+1\le3^q$ and $\ell_d\ge\log3$ to bound the resulting sum by $3(q+1)(\ell+\ell_d)$. In fact the sum of the heights of all the roots of $P$, counted with multiplicity, is at most $B$. To see this, use the multiplicativity of the Gauss norm at nonarchimedean places and the multiplicativity of Mahler measure at archimedean places, bounding the latter by the coefficient sum. Sum over a field containing all roots and use the product formula on the leading coefficient. In particular $h(\alpha)\le B$, and $h(\gamma),h(P(0))\le B$ for the leading coefficient $\gamma$ and the constant coefficient.

Let $\mu$ be the multiplicity of $\alpha$ and write $P(T)=(T-\alpha)^\mu R(T)$, so that $R(\alpha)\ne0$. It suffices to distinguish the chosen root from the other roots at a finite prime; a splitting field and the full discriminant of the squarefree part are not needed. Let $S$ consist of the finite primes of $K$ where one of
$$
c, 3A_0, \gamma, P(0), R(\alpha)
$$
is not a unit. The normalized radical of a nonzero algebraic number is at most twice its height by the product formula; for a nonzero rational integer it is at most its height. We have $h(c),h(3A_0)\le B$. Moreover
$$
R(\alpha)=\sum_{i=\mu}^{2q}\binom{i}{\mu}P_i\alpha^{i-\mu},
$$
where $P_i$ are the coefficients of $P$. At every finite place the ultrametric estimate applies, and at every archimedean place bound the binomial coefficients by $2^{2q}$. The coefficient sum bound and the affine height of the coefficients then give
$$
h(R(\alpha))\le B+2q h(\alpha)+2q\log2\le(2q+2)B.
$$
Writing $s_K(S)$ for the normalized logarithmic sum over $S$, we conclude
$$
s_K(S)\le6B+2h(R(\alpha))\le14q B.
$$

At a prime outside $S$, $t$ is a unit, and $\alpha$ is also a unit because $P$ has integral coefficients and unit leading and constant coefficients. Division by the monic linear polynomial $T-\alpha$ shows that $R(T)$ is integral at the prime. If $t\equiv\alpha$ at this prime, $R(t)$ is a unit. Since $P(t)=3A_0t^qw^2$ for an integer $w$, the order of $t-\alpha$ must be even. The number $z=t/\alpha$ is different from zero and one: $P(t)\ne0$ for two distinct triples with common maximum, since the smaller entries are distinct when $m\ge5$. We may exclude the smaller maxima at the outset, since the triples with maximum one or two are unique. The even order at each of these primes gives
$$
r_K(z)\le s_K(S)+\tfrac12h(1-z)\le s_K(S)+\tfrac12(h(z)+\log2).
$$
Choose a primitive element $\theta=\lambda+k\alpha$ with $0\le k\le n^2$. Indeed, for each pair of distinct embeddings at most one integer value of $k$ prevents their separation; fewer than $n^2$ choices are forbidden. Since $h(\lambda)\le\ell/2\le U/2\le B/12$ and $16q^2+1\le9^{q+1}$, we have $\log(n^2+1)\le(q+1)U=B/3$. The local triangle inequality, including the coefficient $k$, gives
$$
h(\theta)\le h(\lambda)+h(\alpha)+\log(n^2+1)\le17B/12.
$$
Lemma~\ref{lem:disc} now gives $\delta_K\le n(17B/6+\log2)<3nB\le12qB$, since $B/6\ge2\log3>\log2$. Since $h(\alpha)\le B$, we have $h(t)\le h(z)+B$. Since $t$ belongs to the quadratic field of $\lambda$, $\log t\le2h(t)$. The leading-term estimate gives $L\le2qh(t)+3q\log(3c)$, as required.
\end{proof}

\section{Explicit height comparisons}\label{sec:height}

Order the triples so that $d<e$. Recall the identities
\begin{align*}
(3d+2)m+2d&=3(a+b)^2, &
(3d-2)m-2d&=3(b-a)^2,\\
(3e+2)m+2e&=3(u+v)^2, &
(3e-2)m-2e&=3(v-u)^2.
\end{align*}
The Markoff tree gives $m\ge5$, $b\ge2a$, $v\ge2u$, $d,e<m$, and $\gcd(m,d)=\gcd(m,e)=1$. The entries are pairwise coprime, none is divisible by $3$ or $4$. Set
$$
g=\gcd(d,e), 
l=\operatorname{lcm}(m,d,e)=mde/g,
$$
and use the projective point
$$
P=[l/m:l/d:l/e:l]=[X:Y:Z:W].
$$
These four positive integral coordinates are primitive. Define eight homogeneous linear forms by
$$
X,Y,Z,W,2X+2Y+3W,2X+2Y-3W,2X+2Z+3W,2X+2Z-3W.
$$
Their zero sets are eight hyperplanes in $\mathbb P^3$. The four last values at $P$ are, respectively,
$$
3(e/g)(a+b)^2, -3(e/g)(b-a)^2,
3(d/g)(u+v)^2, -3(d/g)(v-u)^2.
$$
Every pair of distinct triples with common maximum lies off the arrangement.

We use the reciprocal coordinates in the next section. First we give the geometric comparison that forces the smaller parent to be small. The height functions below are exact projective heights on the indicated projective graph models.

\section{Heights of the two rational slopes}
We now make the estimate that forces the smaller parent to be small quantitative. For the two triples let $(p_i:q_i)$, $i=1,2$, be the reduced rational slopes
$$
s_1=2b/a-3m, 
s_2=2v/u-3m,
$$
with $q_i>0$. Write $a_1=a$, $a_2=u$. Then $m\le |s_i|\le3m$, $q_i=a_i/\gcd(2,a_i)$, and $|s_i+3m|\le2m/a_i^2$. Distinct sorted triples give distinct slopes. Set
$$
F_i=p_iq_i(p_i^2+4q_i^2), 
\Delta=p_1q_2-p_2q_1.
$$
On $\mathbb P^1\times\mathbb P^1$ take the boundary consisting of the four fixed values $0,\infty,2i,-2i$ in each factor and the diagonal. Blow up the four points where the diagonal meets both fixed-value divisors. Let $D$ be the reduced total boundary and $E$ the sum of exceptional divisors. The logarithmic canonical class is $(3,3)-E$.

The blowup is the graph closure of the rational map $\psi$ defined by the 26 bihomogeneous forms of bidegree $(4,4)$:
\begin{itemize}
\item $\Delta$ times all 16 monomials of bidegree $(3,3)$;
\item $F_1$ times the five degree-four monomials in $p_2,q_2$;
\item $F_2$ times the five degree-four monomials in $p_1,q_1$.
\end{itemize}
Their ideal sheaf is precisely the ideal of those four points. Thus $\psi^*\mathcal O(1)$ has class $(4,4)-E$. The difference between the height of $\psi$ and the sum of the two projective-line heights is an exact height of $K+D$. For the ample divisor use the sum of the three graph-embedding hyperplane classes.

Write $h_i=\log|p_i|$ and $G=\gcd(F_1,F_2,\Delta)>0$. Since the two coordinate pairs are primitive, the greatest common divisor of the 26 values is exactly $G$. For the following calculation put
$$
t_i=|F_i|/|p_i|^4, 
\delta=|\Delta|/|p_1p_2|.
$$
Then
$$
h_{K+D}=3(h_1+h_2)+\log\max(t_1,t_2,\delta)-\log G.
$$
The truncated count outside $2$ equals $\log\operatorname{rad}_{\mathrm{odd}}(F_1F_2\Delta)$ because the four points stay distinct at every odd prime. Inserting the identity
$$
\log|F_1F_2\Delta|=5(h_1+h_2)+\log(t_1t_2\delta)
$$
into the preceding expression separates the finite and real contributions.

If $p^j\mid m$ is an exact odd prime power, then $p_i,q_i$ are units at $p$ and $v_p(p_i^2+4q_i^2)\ge2j$ for both $i$. This follows from
$$
(2b_i-3ma_i)^2+4a_i^2=m^2(9a_i^2-4).
$$
Therefore $v_p(F_1F_2\Delta)-v_p(G)\ge4j$, because $v_p(G)\le v_p(\Delta)$. At every other odd prime the same difference is at least one if the product vanishes modulo that prime. The contribution at $2$ is nonnegative before truncation. After the truncated count is subtracted, the finite contribution is at least $3\log m-3\log2$.

Since $\max(t_1,t_2,\delta)\ge t_2$, the real contribution added to $-2(h_1+h_2)$ is at least $-\log t_1-\log\delta$. The elementary estimates
$$
t_i=\frac{1+4/s_i^2}{|s_i|}\le\frac5{4m},
\delta\le \frac4{m\min(a_1,a_2)^2}
$$
give a lower bound $2\log m+2\log\min(a_1,a_2)-\log5$ for that contribution. Also $h_1+h_2\le2\log m+\log(a_1a_2)+2\log3$. Combining these bounds yields
$$
h_{K+D}-N^{(1)}_{D,S}\ge
\log m-2\log\max(a_1,a_2)-\log3240.
$$
The estimates on the parents, $d_i\le2m/a_i^2$, give
\begin{theorem}\label{thm:slopes}
For the surface constructed from the two rational slopes,
$$
h_{K+D}-N^{(1)}_{D,S}\ge\log\min(d,e)-\log6480,
h_A\le20\log m+\log(5\cdot3^{10}).
$$
\end{theorem}
The ample-height estimate follows directly from $h_\psi\le4(h_1+h_2)+\log5$ and the sum of the graph height and the two projective-line heights.

\section{The models in reciprocal coordinates}
The next two models use graph embeddings of blowups of linear subspaces. Blowing up a linear subspace gives the closure of the graph of projection from that subspace; see \cite[Chapter II, Section 7]{Hartshorne}. The height of each projective factor is the standard projective height. A sum of its pullback hyperplane classes is ample on the graph. Signed combinations of the factor heights, together with the corresponding principal Weil functions, give exact heights for the canonical and boundary divisors. The logarithmic canonical height is their sum.

\subsection{The threefold when the smaller parent is small}
The calculation for the two rational slopes allows us to restrict the threefold argument to $d\le\sqrt m$. In this range we do not need the hyperplane $2X+2Y-3W=0$. Only four blowup centers are necessary, and the logarithmic canonical height can be read directly from the projection factors.

Keep the notation of Section~\ref{sec:height}, and retain the following seven forms:
$$
X,Y,Z,W,A_+=2X+2Y+3W,B_+=2X+2Z+3W,B_-=2X+2Z-3W.
$$
The only line contained in at least three hyperplanes is $\ell$, defined by $W=B_+=B_-=0$. The points contained in at least four hyperplanes are
$$
\begin{array}{c|c}
P_1 &[0:0:1:0]\\
P_2 &[0:1:0:0]\\
P_3 &[-3:0:0:2]\\
P_4 &[1:0:-1:0]\\
P_5 &[1:-1:-1:0].
\end{array}
$$
These lists follow by taking spans of the seven coefficient vectors. A two-dimensional span containing at least three vectors gives the line; a three-dimensional span containing at least four gives a listed point. Only $P_2,P_4,P_5$ belong to $\ell$.

Blow up $P_1,P_2,P_3$, then the strict transform of $\ell$. The resulting smooth projective threefold $Y$ has reduced total boundary with simple normal crossings. To verify this, at $P_1$ and $P_3$ the four planes have no common triple line, so blowing up the point gives four lines with only ordinary double intersections in the exceptional plane. At $P_2$, the exceptional plane has one triple intersection, corresponding to the direction of $\ell$. Blowing up the strict transform of the line resolves this intersection. More explicitly, near that direction the exceptional plane has equation $z=0$, the line has ideal $(x,y)$, and the three strict planes through the line are distinct linear combinations of $x,y$. The blowup of $(x,y)$ separates them while preserving transversality with $z=0$. At the unblown points $P_4,P_5$, there are three planes through the line and a fourth plane transverse to it. The local model is again the blowup of $(x,y)$ with the additional boundary $z=0$. A point outside these centers already has normal crossings, or lies on the triple line alone. This proves the assertion. All the nonzero minors of the seven forms have prime divisors in $\{2,3\}$, so the argument and the boundary construction also hold at good primes.

The threefold is the closure of the graph of the four projections, using the following coordinate tuples:
$$
(W,B_+), (X,Y,W), (X,Z,W), (Y,Z,A_+).
$$
The last three projections blow up the three distinct points. After these blowups the pullback of the ideal of $\ell$ is the ideal of its strict transform times the exceptional ideal at $P_2$. This follows in the affine charts of the blowup of a point on a line, by factoring out the common exceptional coordinate from its two linear equations. Thus the remaining graph is the blowup of the strict transform of $\ell$. This identifies $Y$ with a closed subvariety of $\mathbb P^3\times\mathbb P^1\times(\mathbb P^2)^3$.

Let $H_0$ denote the hyperplane $W=0$ pulled back from the base, and write $H_\ell,H_1,H_2,H_3$ for the hyperplanes defined by the first coordinate in the respective projection factors. The logarithmic canonical class satisfies
$$
K_Y+D\sim3H_0-E_\ell-E_1-2E_2-E_3.
$$
Indeed a blowup at a generic point of a center of codimension $r$ lying in $t$ planes subtracts $(t-r)E$ from the logarithmic canonical class. Also
$$
E_i\sim H_0-H_i,  E_\ell+E_2\sim H_0-H_\ell.
$$
Consequently
$$
K_Y+D\sim-H_0+H_\ell+H_1+H_2+H_3.
$$
Use the signed sum of the standard factor heights for $h_{K_Y+D}$, with the corresponding principal corrections in the local Weil functions. Use the sum of the five factor heights for the ample height.

For two distinct triples with common maximum the base height is $\log l$. The point projections $(X,Y,W)$ and $(X,Z,W)$ have heights $\log(md)$ and $\log(me)$, respectively, by the coprimality of $m$ with both parents. For the line projection, recall $B_+=3(d/g)(u+v)^2$. Each odd prime dividing $me$ is coprime to $u+v$ by $u^2+v^2=me$ and the coprimality of the triple. Neither $m$ nor $e$ is divisible by three or four, and they are coprime. Hence
$$
\gcd(W,B_+)\le2d/g,
$$
so the line height is at least $\log(me/2)$. The last point projection satisfies $\gcd(Y,Z)=m$ and $A_+=3(e/g)(a+b)^2$. The same argument gives $\gcd(Y,Z,A_+)\le2$. Since $A_+\ge3l$, its height is at least $\log(3l/2)$. We have proved
$$
h_{K_Y+D}\ge\log(3m^3de^2/4).
$$

Outside $2,3$, meeting the boundary is equivalent to meeting one of the original seven hyperplanes. The product of the defining values has prime divisors dividing $3lR'$, where
$$
R'=(a+b)(v^2-u^2)\le\sqrt{2md}me.
$$
Thus $N^{(1)}_{D,S}\le\log(lR')$. Subtracting, we obtain the improved comparison in the range of interest:
$$
h_{K_Y+D}-N^{(1)}_{D,S}\ge\tfrac12\log(m/d)+\log g-\log2.
$$
The ample height satisfies $h_A\le5\log l+4\log7\le15\log m+4\log7$.

The affine cover and local equations used in the quantitative theorem are verified in Appendix~\ref{app:charts}.

\subsection{The surface for a fixed parent}
Fix the first parent $c=d$. We will use only the square identity for $a+b$ from the first triple, and both square identities from the second. In the coordinates $[X:Y:W]=[e:m:me]$, retain the six forms
$$
X,Y,W,A_+=2cX+(3c+2)W,B_+=2X+2Y+3W,B_-=2X+2Y-3W.
$$
Their only triple intersection points are the common zero loci of $(X,W)$ and $(W,B_+)$. Indeed, the absolute values of the nonzero three-by-three minors belong to the list
$$1,2,3,4,12,2c,4c,24c,3c+2,2(3c+2),4(3c+1).$$
The only vanishing triple determinants are those of $X,W,A_+$ and $W,B_+,B_-$. Thus the incidence relations hold for every positive integer $c$ and persist outside the primes dividing $6c(3c+1)(3c+2)$. Blowing up these two points resolves the boundary. The graph uses only the base and the two projections $(X,W)$ and $(W,B_+)$, which are independent of $c$.

Writing $H_0,H_1,H_2$ for the respective hyperplane classes and $E_1,E_2$ for the exceptional curves, we have
$$
K_Y+D\sim3H_0-E_1-E_2\sim H_0+H_1+H_2.
$$
Use the sum of these factor heights both for $h_{K_Y+D}$ and for the ample height, with the appropriate principal Weil functions. The first two heights are $\log(me)$ and $\log m$, respectively. Since $B_+=3(u+v)^2$, every odd prime dividing $me$ is coprime to $B_+$. Neither parent nor maximum is divisible by four, and they are coprime. Thus $\gcd(W,B_+)\le2$. The last factor height is at least $\log(me/2)$. Consequently
$$
h_{K_Y+D}\ge\log(m^3e^2/2).
$$
Outside the primes of bad reduction the truncated count is at most
$$
\log(me(a+b)(v^2-u^2))\le\log(\sqrt{2mc}m^2e^2).
$$
We obtain
$$
h_{K_Y+D}-N^{(1)}_{D,S}\ge\tfrac12\log(m/c)-\log3,
$$
and $h_A\le5\log m+\log7$. The six lines have the same intersection pattern outside the primes dividing their nonzero minors and $2,3$; the boundary construction is therefore valid at those primes.

The affine-coordinate bounds for this surface are given in Appendix~\ref{app:charts}.

\section{The quantitative height inequalities}\label{sec:quant}
We state the arithmetic results with the normalizations used here. The constants are specified in the published statements of Alp\"oge and collaborators \cite{AlpogeV,AlpogeABC}; their formal proof checks are recorded separately in \cite{SutherlandV,SutherlandABC}. The qualitative framework is Vojta's truncated height inequality \cite[Conjecture 2.3]{Vojta}.

OpenAI's effective theorem also computes the exceptional set and the additive constant for fixed geometric data and bounded point degree \cite[Theorem A]{OpenAIVojta}. Its companion gives explicit rational $abc$ and height inequalities for curves with bounded field degree \cite[Theorems A--C]{OpenAIABC}. Here the path construction allows the field degree to grow with $q$. The explicit formula uniform in that degree, stated below, is the one used in the final estimates.

An integral polynomial is bounded by $g$ if its total degree is at most $g$ and its coefficient sum in absolute value is at most $2^g$. A rational function has algebraic size at most $g$ over independent functions $x_1,\ldots,x_n$ if it satisfies a nonzero integral polynomial in these functions and the rational function, bounded by $g$.

\begin{theorem}[Quantitative Vojta for rational points, Alp\"oge and collaborators]\label{hyp:V}
Let $Y/\mathbb Q$ be smooth, geometrically integral and projective, of dimension $n=2$ or $3$. Let $D$ be a reduced normal crossings divisor, $K_Y$ the divisor of a nonzero rational top form and $A$ a big Cartier divisor. Suppose that the following data have size at most $g\ge1$:
\begin{enumerate}
\item A cover by $q+1$ nonempty affine charts, with tuples of $s$ nonzero rational functions generating their coordinate algebras, such that $q+s\le g$. The first tuple generates the function field and contains $n$ algebraically independent functions $x_1,\ldots,x_n$.
\item The coefficient of the rational top form in these independent functions, local equations of $K_Y,D,A$ on each chart, and $n+1$ rational sections $\sigma_0,\ldots,\sigma_n$ of $\mathcal O(A)$, such that $\sigma_0\ne0$ and the ratios $\sigma_i/\sigma_0$ are algebraically independent. All these functions and the chart generators have algebraic size at most $g$.
\item Local Weil functions for the three divisors, defined off their supports, with a common modulus $N(M)$ as follows. At a place $w$ write $b_w(M)=\max(|M|_w,|M|_w^{-1})$. If all chart generators have absolute values at most $b_w(M)$, then the absolute difference between a Weil function and minus the logarithm of the norm of its local equation is at most $\log b_w(N(M))$. This holds for every positive integer $M$ at every place of every number field, with $N(M)$ a positive integer.
\end{enumerate}
Fix a set $S_{\mathrm{fin}}$ of rational primes, and include the infinite place in $S$. For $0<\epsilon<1$, put
$$
J=T_5(10^{16}(g+1)^5),
$$
$$
B=T_3((\lfloor1/\epsilon\rfloor+2)^{2^{2\cdot10^{15}(g+2)^5}}),
$$
$$
C=B+(8+\epsilon)\log N(J!)+2(\log2+\sum_{p\in S_{\mathrm{fin}}}\log p).
$$
A rational point belonging to every chart, avoiding the supports of $K_Y,D,A$ and at which $\sigma_0$ is a unit either satisfies
$$h_{K_Y+D}\le N^{(1)}_{D,S}+\epsilon h_A+C,$$
or is a zero of a nonzero integral polynomial in $x_1,\ldots,x_n$ bounded by $\max(J,B)$.
\end{theorem}

\begin{proof}
Specialize \texttt{VojtaConjecture.Statement} of \cite{AlpogeV,SutherlandV} to base field and point field $\mathbb Q$, relative degree bound one, and section power one. Its size parameter is $g$; the functions \texttt{fiveExponentials} and \texttt{threeFold} give $J$ and $B$. The discriminant term is zero. Appendix~\ref{app:arithmetic} checks the local heights, the exceptional polynomials and the normalizations against the published definitions.
\end{proof}

\begin{theorem}[Explicit abc inequality uniform in the field degree, Alp\"oge and collaborators]\label{thm:abcsharp}
For every number field $K$ of degree $n$ and $z\in K\setminus\{0,1\}$,
$$h(z)\le\tfrac32r_K(z)+D_*\delta_K+C_*(1+\log n)^{D_*},$$
where $D_*=2^{24576}$ and $C_*=2^{2^{196608}}$.
\end{theorem}
\begin{proof}
Take $t=1$ in \texttt{SlopeOneExplicit} of \cite{AlpogeABC}. This definition is part of the theorem \texttt{AllDegrees} in the file \texttt{AbcInequalityRelative.lean}. See \cite{SutherlandABC} for the corresponding proof report. Its logarithmic radical counts precisely the finite primes where $z$ or $z-1$ is not a unit; the absolute height and logarithmic root discriminant are divided by $n$. These are the conventions of Section~\ref{sec:vo}.
\end{proof}

\section{The explicit cutoff}
We use two elementary estimates for the numerical comparisons. For $i\ge3$ and $x\ge10$,
$$T_i(x+1)\ge T_i(x)^{1024}.$$
For $i=3$, the ratio of the base-two logarithms is $2^{2^x}\ge1024$; the inequality persists for larger indices. Further, if $V\ge1$ and $L\ge1$ with
$$L/(1+\log(2L))<V,$$
then $L<4V\log(4V)$. The ratio on the left is increasing for $L\ge1$. At $L=4V\log(4V)$ the denominator is at most $4\log(4V)$.

\subsection{The first polynomial relation}
First consider pairs of distinct triples with $d\le\sqrt m$. Apply Theorem~\ref{hyp:V} to the seven-hyperplane model with $g=13$ and $\epsilon=1/120$. Its $J=T_5(a_0)=E$. Since
$$2\cdot10^{15}15^5+4<a_0,$$
the $B$ in the height bound is less than $J$. The modulus $(840M)^{200}$ gives $C<10^8E^2$, including the excluded primes $2,3$. The height comparison on that model yields
$$
\tfrac18\log m\le C+\log2+(1/30)\log7
$$
outside its polynomial exceptions. In particular $L<10^9 E^2$.

Inside a polynomial exception, multiply the reciprocal polynomial by $(mde)^E$. We obtain a nonzero integral polynomial in $(m,d,e)$ with individual degrees at most $E$ and coefficient sum at most $2^E$. After specializing at $d$, its coefficient sum in $(m,e)$ is at most $2^E d^E$. If the specialization is zero, then a nonzero coefficient polynomial in $d$ vanishes. The rational-root theorem applied to the primitive integer polynomial in $d$ bounds every positive integer root by $2^E-1$: after removing any initial powers of $d$, the root divides its nonzero constant coefficient, which has absolute value at most $2^E-1$ since another coefficient is nonzero. The restriction on Markoff entries improves this to
\begin{equation}\label{eq:verticalparent}
d\le2^E-3.
\end{equation}
The two largest integers in that interval cannot be Markoff entries: $2^E-1$ is divisible by three, since $E$ is even; $2^E-2$ is congruent to six modulo eight, while an even Markoff entry is congruent to two modulo eight. The latter assertion follows from $4\nmid d$ and the fact that each odd prime dividing a Markoff entry is one modulo four.
The same argument gives more information about the possible parent entries for each exceptional polynomial. Write the exceptional polynomial in the reciprocal variables as a polynomial in $1/m$ and $1/e$, with coefficient polynomials in the reciprocal parent variable $Y$, and select a nonzero coefficient polynomial $f(Y)\in\mathbb Z[Y]$. If $c_1,\ldots,c_r$ are distinct positive integers at which the specialization vanishes identically, then every $1/c_i$ is a root of $f$. By Gauss's lemma the product of the primitive factors $c_iY-1$ divides $f$ in $\mathbb Z[Y]$. Consequently
$$
r\le E, \text{ and } \prod_{i=1}^r c_i\mid\operatorname{lc}(f), \text{ and } \prod_{i=1}^r c_i\le2^E.
$$
For each supplied exceptional polynomial these parents are contained in the divisor list of a single explicit integer. This divisor list depends on the particular polynomial. The quantitative theorem supplies a finite family of possible polynomials, not a single equation valid at every exceptional point.
When the specialization is nonzero the differences of powers of $m$ or $e$ are at most $E$. Comparing monomials either gives $\log m\le E\log2+E\log d$, or gives
$$|j\log e-kL|\le E\log2+E\log d+E\log3$$
with $1\le j\le E$. The descent estimate then yields either $L\le2EW$ or a path for the second triple such that
$$
q\le2E, \text{ and }\log(3c)\le W=E\log2+E\log(3d)+5E.
$$
In particular, in the notation of Lemma~\ref{lem:pathdata},
$$
U\le E\log(6d)+5E+\log(3d)\le5E\log(6d).
$$

\subsection{Bounding the path by the inequality uniform in the field degree}
Apply Theorem~\ref{thm:abcsharp} to the field and parameter of Lemma~\ref{lem:pathdata}. Its half-height bound for the radical implies
$$
h(z)\le6s_K(S)+4D_*\delta_K+4C_*(1+\log n)^{D_*}+3\log2.
$$
With the sharper bounds $s_K(S)\le14qB$, $\delta_K\le12qB$, we obtain
$$
h(t)\le(85+48D_*)qB+4C_*(1+\log n)^{D_*}+3\log2.
$$
Since $85<D_*$, the coefficient of $qB$ is less than $49D_*$. For $n\le8E$,
$$C_*(1+\log(8E))^{D_*}<E.$$
Indeed, writing $X=T_3(a_0)$, the base-two logarithm of the left side is at most $2^{196608}+D_*(X+2)<2^X=\log_2 E$. Thus
$$L\le98D_*q^2B+8qE+6q\log2+3q\log(3c).$$
Here $B=3(q+1)U$, $q\le2E$ and $U\le5E\log(6d)$. Therefore $q^2(q+1)U\le41E^4\log(6d)$, using $E\ge20$. The leading contribution is at most $294\cdot41D_*E^4\log(6d)$; all remaining terms together fit within the difference to $12500D_*E^4\log(6d)$. The elementary alternatives also satisfy the same bound. In other words, if the initial polynomial does not vanish identically after fixing $d$, then
\begin{equation}\label{eq:nonvertabc}
L<A\log(6d), \text{ and } A=12500D_*E^4.
\end{equation}

\subsection{The smaller parent}
\begin{theorem}\label{thm:parentsmall}
If distinct sorted triples have common maximum $m\ge T_9(a_0+1)$, then their smaller parent satisfies $d\le2^E-3$.
\end{theorem}

Set $\eta=1/(2A)$. If $d<m^\eta$ and the parent equation has nonzero specialization, \eqref{eq:nonvertabc} gives $L<A\log6+L/2$, so $L<4A$.

To treat the other values, apply Theorem~\ref{hyp:V} to the surface for the two slopes with tolerance $\epsilon=\eta/40$. The geometric size is at most 130, so the exponent parameter in the height bound is at most
$$b_s=2\cdot10^{15}133^5.$$
Since $80A+2<E^5$, we may bound both the polynomial bound and $J$ by
$$U_1=T_3(E^{5\cdot2^{b_s}}).$$
The height error satisfies $C<10^8U_1^2$ by the modulus $M^{10}$ of the slope model, including the excluded prime $2$.

Outside polynomial exceptions, if $d\ge m^\eta$, Theorem~\ref{thm:slopes} gives
$$
(\eta/2)\log m\le C+\log6480+(\eta/40)\log(5\cdot3^{10}),
$$
and hence $L<U_1^{30}$. Inside the exceptional set write $D_0,H_0$ for the degree and coefficient sum of a nonzero polynomial in the two slopes. Then $D_0,\log H_0<U_1$, and Theorem~\ref{thm:slope} gives
$$
L<\left(10^{22}D_0^{10}(\log H_0+D_0(1+\log2000))^3\right)^2
<10^{50}U_1^{26}<U_1^{30}.
$$
Here $1+\log(2L)\le5L^{1/8}$ and $1+\log L\le4L^{1/8}$ for $L\ge1$, as follows by maximizing the corresponding ratios. For repeated maxima above these bounds we have $d<m^\eta\le\sqrt m$, and the threefold model applies.

For the tower comparison, the ratio of the base-two logarithms of $T_5(a_0+1)$ and $E$ is $2^{T_3(a_0+1)-T_3(a_0)}$; it is greater than $2^{b_s+4}$. Thus $E^{5\cdot2^{b_s}}+1<T_5(a_0+1)$ and the elementary tower inequality gives $2U_1^{30}<T_8(a_0+1)$. Since $\log_2 m<L/\log2<2L$, the slope bounds, the initial bound $10^9E^2$, and the bound for a nonzero specialization $4A$ prove Theorem~\ref{thm:parentsmall}. This also gives the more precise alternative used in the final comparison: either \eqref{eq:verticalparent} holds or $L$ is bounded by $\max(U_1^{30},10^9E^2,4A)$.

\subsection{A prescribed smaller parent and the global bound}
Fix the smaller parent $c=d$ and put
$$g_c=\max(15,\lceil\log_2(32c+82)\rceil),$$
$$F_c=T_5(10^{16}(g_c+1)^5).$$
\begin{theorem}\label{thm:fixedparent}
If distinct sorted triples have common maximum $m$ and smaller parent $c$, then
$$m<2^{34000D_*F_c^4}.$$
\end{theorem}
The fixed-parent surface has size at most $g_c$. Also, $\log(3c)<g_c<F_c/100$. In particular, $F_c>E$.

Apply Theorem~\ref{hyp:V} with tolerance $1/40$. Its polynomial bound is $F_c$, since
$$
2\cdot10^{15}(g_c+2)^5+3<10^{16}(g_c+1)^5
$$
for $g_c\ge15$. The excluded primes divide $6c(3c+1)(3c+2)$, so the sum of their logarithms is at most $3\log(20c)$. The local modulus $(6M)^{40}$ and the inequality $\log(3c)<g_c$ give $C<10^8F_c^2$. Outside polynomial exceptions, the height comparison on the fixed-parent surface yields
$$
\tfrac38\log m\le C+\log3+\tfrac12\log c+(1/40)\log7,
$$
so $L<10^9F_c^2$.

Inside a polynomial exception in the affine functions $x=1+1/m$, $y=1/e$, substitute these functions and multiply by $(me)^{F_c}$. The resulting equation is nonzero, has individual degrees at most $F_c$ in $(m,e)$, and has coefficient sum at most $4^{F_c}$: substitution of $1+1/m$ costs a factor at most $2^{F_c}$ in the coefficient sum. Comparing monomials, either $\log m\le F_c\log4$ or
$$
|j\log e-kL|\le F_c\log4+F_c\log3
$$
with $1\le j\le F_c$. By the descent estimate, either $L\le14F_c^2$ or the second triple has a path with $q\le2F_c$ and $\ell=\log(3c')\le7F_c$, where $c'$ is the starting entry of the path. We used the precise error bound $\log5+4\log2$ per unit of the denominator in the descent, since $\log4+\log3+\log5+4\log2=\log960<7$.

For the second triple apply Lemma~\ref{lem:pathdata} with $q\le2F_c$ and $U=\log(3c)+\ell\le(701/100)F_c$. As above,
$$
h(t)\le49D_*qB+4C_*(1+\log(8F_c))^{D_*}+3\log2.
$$
The inequality $C_*(1+\log(8F_c))^{D_*}<F_c$ follows from its established value at $E$, since $F_c>E$ and $X/(1+\log(8X))^{D_*}$ increases when $1+\log(8X)>D_*$. Consequently,
$$
L\le98D_*q^2B+8qF_c+6q\log2+3q\ell
<17000D_*F_c^4.
$$
Indeed $q^2(q+1)U\le57F_c^4$ and $B=3(q+1)U$, so the first term is at most $294\cdot57D_*F_c^4=16758D_*F_c^4$. The remaining terms are at most $58F_c^2+12F_c\log2$. The elementary alternatives and the bound outside polynomial exceptions are smaller than $17000D_*F_c^4$ as well. Since $\log_2m<2L$, this proves Theorem~\ref{thm:fixedparent}.

We now finish the proof of Theorem~\ref{thm:main}. The proof of Theorem~\ref{thm:parentsmall} gives two alternatives: either $d\le2^E-3$ or $L$ is bounded by $\max(U_1^{30},10^9E^2,4A)$. All are smaller than $17000D_*F^4$. To check the only non-immediate comparison, use $2^{b_s}<E/2$ and $(5/2)\log_2E<E$ to obtain
$$5\cdot2^{b_s}\log_2E<E^2.$$
Thus $U_1<T_4(E^2)$, which gives $U_1^{30}<F$ by the tower inequalities. In the remaining alternative, $c=d\le2^E-3$. Now $32c+82\le2^{E+5}-14$, so $g_c\le E+5$ and $F_c\le F$. Theorem~\ref{thm:fixedparent} yields
$$m<2^{34000D_*F_c^4}\le M_*.$$

Finally, $34000D_*<F$, and $10^{16}(E+6)^5+1<T_5(a_0+1)$ by the tower inequality. It follows that $34000D_*F^4<F^5<T_{10}(a_0+1)$, and hence $M_*<T_{11}(a_0+1)$, proving Theorem~\ref{thm:main}. The largest constant comes from treating the bounded parent entries individually. The explicit bound is much larger than the current computational verification range.

\section*{Acknowledgment and declaration of AI use}
I thank Ser Peow Tan for his encouragement. OpenAI's ChatGPT assisted in developing the arguments, checking calculations, and revising the manuscript.

\appendix
\section{Affine charts and local height data}\label{app:charts}
We collect the coordinate calculations needed for the explicit constants. The main text uses only their resulting sizes and local bounds.

\subsection{The three-dimensional model}
The graph admits a cover by six affine product charts. The table gives the five denominators in each chart, using the forms themselves.
$$
\begin{array}{ccccc}
W&W&W&W&A_+\\
Y&B_+&Y&X+W&Y\\
X+Y&W&X+Y&X&Y+Z\\
X+Z&B_+&X&X+Z&Y+Z+A_+\\
Z+W&W+B_+&Y+W&Z+W&Z\\
Y+Z&W+B_+&X+Y&Z&Y+Z
\end{array}
$$
The columns correspond to the base, line and three point projections, respectively. Each denominator is a sum of forms in the relevant projection basis. All of these forms are positive for two distinct triples with common maximum, so every chart contains the point from the two triples.

To check the cover, it is enough to consider geometric closed points of the smooth graph. At each such point choose a formal arc from the arrangement complement specializing to it. Such arcs exist by regular local parameters and a generic choice of leading coefficients. The forms of order above a given threshold constitute a flat of the arrangement. The resulting chain of flats need not be complete, because orders may tie. There are 322 chains, including the empty chain and the 125 complete flags. Here a flat is a proper nonempty set of row vectors containing every row in its span; a chain is a strictly increasing sequence of such sets. Assign to a form the first position in the chain at which it enters, or one more than the chain length if it does not enter. If, for each factor basis of a row, its chosen denominator contains exactly one summand of maximal assigned position in that basis, that row contains the limiting point.

Exact row reduction checks this criterion for 302 chains. In each of the remaining 20 chains the form $A_+$ has higher order than $Y,Z,W$, and the latter three have the same minimal order among all the forms. All five projection bases contain a form of this minimal order. Write $x,y,z,w$ for the leading coefficients at that common order of $X,Y,Z,W$, using zero for a higher order. Thus $y,z,w\ne0$ and $2x+2y+3w=0$. Put $b=2x+2z+3w$. If $b\ne0$ and $x+w\ne0$, the second row works. If $x\ne0$ and $y+z\ne0$, the third row works, since $x+y=-3w/2\ne0$. If $b=0$, then $y=z$, and the sixth row works: $y+z=2y\ne0$ and $w+b=w\ne0$. Otherwise, if both the second and third rows fail, then $x=-w$, $y=-w/2$, $z=w/2$ and $b=2w$. Thus $z+w=3w/2$, $y+w=w/2$ and $w+b=3w$ are nonzero, and the fifth row works. This proves the cover in all tied cases as well. The preceding argument treats the 20 cases without imposing restrictions on the leading coefficients.

In each chart choose three base coordinate ratios as generators, omitting one coordinate that occurs in the base denominator $D_0$. The omitted ratio is recovered by subtracting the other summands from one. Consider the projection with denominator $D_j$. If $D_j=D_0$, its ratios are already generated by the base ratios. If the form $D_0$ belongs to the span of the projection basis, then $D_0/D_j$ is regular in the projection chart and suffices as one new generator, since each projection coordinate ratio is the product of that generator and a linear combination of the base ratios. Otherwise use the usual coordinate ratios in that projection, omitting one member of the denominator sum. The lengths of these six tuples are respectively $5,6,8,8,8,8$. In the first chart the independent functions remain $X/W,Y/W,Z/W$.

For clarity, the local equations are particularly small on this graph. Write $D_0,D_\ell,D_1,D_2,D_3$ for the five denominators of a row. The local equation of $E_i$ is $D_i/D_0$ and the local equation of $E_\ell+E_2$ is $D_\ell/D_0$, by the projection ideal formula. Use the ordinary affine volume form on $W\ne0$. A local equation of its canonical divisor is
$$
(W/D_0)^{-4}(D_\ell/D_0)(D_1/D_0)^2(D_2/D_0)(D_3/D_0)^2.
$$
For the logarithmic canonical divisor use
$$
(W/D_0)^3\frac{XYZWA_+B_+B_-}{W^7}
\prod_{j\in\{\ell,1,2,3\}}(D_j/D_0)^{-1}.
$$
Divide this local equation by the canonical local equation to obtain the boundary equation. The ample local equation is the product of the five chosen factor sections divided by their chart denominators. For the effective ample divisor the first rational section is $1$. The three additional sections are the independent reciprocal coordinates. Each is a section because the chosen factor section includes the base coordinate $W$.

Collecting powers of the linear forms (including the denominator sums), the integral relations $Qf-P=0$ for these local equations have degree at most eight and coefficient sum at most $2^{13}$. It also gives the tuple lengths above. Each generator is a ratio of linear forms. The signed factor Weil functions have absolute coefficient sums at most 13. To verify the local modulus, reconstruct the factor coordinate ratios from the reduced tuples. At the infinite place, omitted ratios have absolute value at most $4b_w(M)$, and the other factor ratios are bounded by $28b_w(M)^2$; at finite places the corresponding bounds are $b_w(M)$ and $b_w(M)^2$, by the ultrametric inequality and integrality of the reconstruction coefficients. Moreover each denominator is a sum of at most four factor coordinates, so its absolute value is bounded by four times the coordinate maximum at infinity and by the maximum at a finite place. Allowing for squared complex absolute values, we use the common modulus $N(M)=(840M)^{200}$. Principal corrections cancel exactly in the differences of Weil functions and local equations.

Recall that the size of the affine cover counts the number of charts minus one plus the maximum tuple length. We may pad each shorter tuple by repeating a nonzero generator. The input size is
$$
(6-1)+8=13.
$$

\subsection{The surface for a fixed parent}
In the last projection factor we may use $(B_+,B_-)$ as the homogeneous coordinate basis, because $B_+-B_-=6W$. We continue to use the original factor heights. The ordinary product cover with the new basis has twelve charts, each with four generators. Take the first base denominator to be $W$ and the first projection denominator also to be $W$. Use the independent functions
$$x=1+X/W, \text{ and } y=Y/W$$
in the first tuple in place of the ordinary base ratios. These generate the same affine coordinate algebra together with the projection ratios. All points from two distinct triples lie in every chart, including those using $B_-$ as denominator, since $u<v$. The canonical local equation on the chart with denominators $D_0,D_1,D_2$ is
$$
(W/D_0)^{-3}(D_1/D_0)(D_2/D_0).
$$
The logarithmic canonical local equation is
$$
(W/D_0)^3\frac{XYWA_+B_+B_-}{W^6}
(D_1/D_0)^{-1}(D_2/D_0)^{-1}.
$$
The quotient gives the boundary equation. The ample local equation is
$$
(W/D_0)(X/D_1)(W/D_2).
$$ Represent the ample divisor by the zero divisor of the product of the three chosen factor coordinates. Its first section is the rational function $1$; multiplying it by $X/W,Y/W$ gives the other independent sections. The point from the two triples belongs to every chart and avoids the supports of all these divisors.

Only the boundary equation depends on $c$. In the new coordinates the six forms, after division by $W$, become
$$
x-1, y, 1, 2cx+c+2, 2x+2y+1, 2x+2y-5.
$$
Using $D_0$ from the base basis $(X,Y,W)$, $D_1$ from $(X,W)$ and $D_2$ from $(B_+,B_-)$, expand and cancel the numerators and denominators of each local equation. The integral relations for these functions have degree at most six. Their coefficient sums are at most $32c+82$. This can be checked by multiplying the displayed linear forms, cancelling common polynomial factors, and taking the sum of the absolute values of the coefficients of the primitive relation. More precisely, each resulting coefficient is affine in $c$; the sums of the absolute linear coefficients and of the absolute constant coefficients are at most 32 and 82, respectively. The coordinate ratios of the new chart bases have bounded coefficients as well. Thus a permissible input size is
$$
g_c=\max(15,\lceil\log_2(32c+82)\rceil).
$$
The old projective ratios are reconstructed from the new ones using $X/W=x-1$ in the first chart and $W=(B_+-B_-)/6$ in the last projection. At odd primes other than three these linear reconstructions have integral coefficients; at two and three the factor $1/6$ introduces at most the corresponding local norm of $6^{-1}$. At the archimedean place the sums and differences have norm bounded by twice the maximum of their terms (four times the maximum for squared absolute values). The signed factor expressions for the local Weil functions have absolute coefficient sums at most ten. Allowing these changes of coordinates, the enlarged modulus $N(M)=(6M)^{40}$ suffices.

\subsection{The surface for the two rational slopes}
For the graph of the two rational slopes use the ordinary product charts of $\mathbb P^1\times\mathbb P^1\times\mathbb P^{25}$: at most 104 charts and 27 generators, giving size at most $103+27=130$. Each point from two distinct triples lies in every chart because each of the 26 forms defining $\psi$ is nonzero for two distinct triples with common maximum. In the affine coordinates $s_1,s_2$, all ratios of graph coordinates have degrees at most eight. If the selected denominators in the line factors are $D_1,D_2\in\{1,s_1\},\{1,s_2\}$, respectively, and the selected graph polynomial is $G$, the local equations of the exceptional sum and the canonical divisor are
$$
G/(D_1^4 D_2^4),  G/(D_1^2D_2^2).
$$
Indeed the exceptional sum is $4H_1+4H_2-H_\psi$ plus the principal divisor of $f_0/(q_1^4 q_2^4)$, where $f_0=\Delta p_1^3p_2^3$ and $H_\psi$ is the chosen graph hyperplane. The local equation of the boundary is $F_1F_2\Delta D_1^3D_2^3/G^2$, with the forms expressed in the affine coordinates. Before cancellation its numerator and denominator have degree at most 16 and coefficient sums at most 50 each. The ample local equation is $f_0/(D_1D_2G)$ in the same coordinates.

The signed factor expressions for $K_Y,D,A$ have absolute coefficient sums at most eight. Thus the local modulus $M^{10}$ works directly with the projective coordinate ratios as generators. The rational sections are $1,s_1,s_2$ and the differential is $ds_1\wedge ds_2$. These data have size at most 130, and their heights and boundary count are the exact ones in the height comparison for the two slopes.

\section{Comparison with the arithmetic statement}\label{app:arithmetic}
We specialize the statement \texttt{VojtaConjecture.Statement} in \cite{AlpogeV,SutherlandV}. Take base field and field of the point both equal to $\mathbb Q$, relative degree bound one, and use $m=1$ in the section-generation condition of that statement. The size condition for the affine cover is $q+s\le g$. Its bounded polynomials have total degree at most the prescribed bound and the sum of absolute integer coefficients at most the corresponding power of two. Its algebraic size is precisely the existence of such a nonzero polynomial in the independent functions and the given function. Thus items 1 and 2 give the data required by the theorem. For the smooth integral proper scheme of the theorem, the affine coordinate condition holds because a rational function regular at every point of an affine open is a global section there. The canonical-divisor condition is expressed by regularity of rational top forms after multiplication by the local equation of their divisor. For the geometrically simple normal crossings divisors used here, after an \'etale local extension at a closed point the branches are smooth and transverse. The resulting local ring is Noetherian, flat and formally smooth over the original local ring, and its maximal ideal is the extension of the original maximal ideal. In its completion the local equation is a unit times a product of part of a regular system of parameters. This is exactly the normal crossings condition in the cited statement. These are the classical properties used in the three graph models constructed above.

On the intersection of the affine charts the independent functions are regular. A polynomial in those functions is a local unit at a rational point precisely when its value is nonzero. Consequently, the exceptional set of the formal statement, apart from the chart, divisor and section loci already excluded in the theorem, is the union of the zero sets of the nonzero bounded polynomials in the independent functions. The degree and coefficient bounds are uniform, so only finitely many such integral polynomials exist. The theorem does not require the same polynomial to vanish at every exceptional point.

We describe the local functions carefully, since the quantitative comparison depends on them. In each graph, a divisor $C$ among $K_Y,D,A$ has an exact expression
$$C=\sum_i n_i H_i+\operatorname{div}(f),$$
where $H_i$ is a chosen hyperplane in factor $i$, $n_i$ are integers, and $f$ is a nonzero rational function. The divisor identity, not just the linear equivalence class, determines $f$ up to a nonzero constant. Fix this constant by the displayed local equations in Appendix~\ref{app:charts}. Let $h_i$ be the chosen homogeneous linear form defining $H_i$. On a product chart with factor denominators $d_i$, a local equation of $C$ is the rational function
$$f_C=f\prod_i(h_i/d_i)^{n_i}.$$
For the threefold, in the order of the five graph factors, the coefficients are $(2,-1,-2,-1,-2)$ for $K_Y$ and $(-3,2,3,2,3)$ for $D$. For the fixed-parent surface they are $(-1,-1,-1)$ and $(2,2,2)$; for the slope surface they are $(2,2,-1)$ and $(-3,-3,2)$. For $A$, all coefficients are one. In each case dividing the displayed local equation by the factor product removes all the chart denominators, leaving the same rational function $f$ on every chart. This verifies the divisor identity directly.

In the formula for $f_C$ all cancellations are made in the function field. In particular, $f_C$ is a unit at every point of the chart outside the support of $C$, even if a chosen hyperplane or a numerator of $f$ vanishes there.

At a point $P$ outside the support of $C$, define
$$
\lambda_C(P,w)=-\log|f_C(P)|_w
+\sum_i n_i\log\frac{\max_j|z_{ij}(P)|_w}{|d_i(P)|_w},
$$
where $(z_{ij})_j$ are homogeneous coordinates in factor $i$. Use the normalization of the cited statement: the residue field norm at a finite place and the square of the usual absolute value at a complex place. This defines a function on the complement of the support, including points at which the summands in an expression using the individual hyperplanes would be undefined. Indeed, on the overlap of two charts the local equations differ by the product of the appropriate powers of the denominator ratios. These ratios cancel exactly against the changes in the second term. For points in the support we may set the function equal to zero.

The difference between this local height and the negative logarithm of the local equation is precisely the sum of the factor ratios displayed above. Bounds for those ratios verify the required modulus. At the rational points coming from our triples, all the original forms and the chosen factor sections are nonzero. At these points, summing over the places cancels the principal term by the product formula and gives exactly the signed sum of projective heights.

At a good prime choose homogeneous integral coordinates, primitive in each factor, and a product chart whose denominators are units. The maxima and denominators in the second term then all have norm one. In the indicated smooth models the local divisor equations extend over the localization of $\mathbb Z$ at this prime. Thus $\lambda_D(P,p)$ is the nonnegative integral order of contact with the reduced total boundary, multiplied by $\log p$. Its minimum with $\log p$ counts precisely a prime at which the reduction lies on that boundary. This identifies the truncated count in the cited statement with the one used in our estimates. All primes where the construction is not valid are included in $S$.

For the threefold, the reduced chart tuples generate all factor ratios: reconstruction of an omitted base coordinate uses at most four summands, and each of the other ratios is either itself a generator or the product of one generator and an integral linear combination of base ratios. At a finite place the ratios are bounded by $b_w(M)^2$; at the infinite place, even with squared absolute values, they are bounded by $784b_w(M)^2$. A denominator sum contains at most four terms, giving a lower bound for the factor maximum divided by the denominator norm. With the signed factor coefficients of absolute sum at most 13 this is dominated by the modulus $(840M)^{200}$. In the fixed-parent graph the change from $(W,B_+)$ to $(B_+,B_-)$ introduces only a division by six and a sum or difference of two terms, together with the shift $X/W=x-1$. The signed coefficient sum at most ten gives modulus $(6M)^{40}$. The two-slope graph uses ordinary coordinate ratios and has modulus $M^{10}$. In each case the local equations and section choices in Appendix~\ref{app:charts} establish all the stated size bounds. For the effective representatives of the ample divisors we use $\sigma_0=1$ and the coordinate functions as the remaining sections, since their poles on the base factor are canceled by a hyperplane in $A$. On the three models the top form is the exterior product of the independent coordinates' differentials (the shift in the fixed-parent model does not change it).

The theorem requires the modulus at $M=J!$; its additional condition for tolerance greater than one does not apply here. For the degree-one specialization its explicit parameters are exactly $J$, $B$ and $C$ in the theorem. The discriminant term vanishes over $\mathbb Q$. This proves the displayed inequality with the normalizations used here.

\begingroup
\small
\raggedright

\endgroup

\bigskip
\noindent\textsc{Institute of Mathematics, Vietnam Academy of Science and Technology}\par
\noindent Vietnam\par
\noindent\href{mailto:dnminh@math.ac.vn}{\nolinkurl{dnminh@math.ac.vn}}\par
\noindent\url{https://minhmath.github.io}

\end{document}